\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=26mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true]{hyperref}
\definecolor{ink}{HTML}{153349}\definecolor{accent}{HTML}{006961}
\hypersetup{linkcolor=accent,citecolor=accent,urlcolor=accent,pdfauthor={Giedrius Keraitis},pdftitle={Local Edgeworth Expansions and the Mode of Reduced-Residue Counts}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\E}{\mathbb E}\newcommand{\Prob}{\mathbb P}
\newcommand{\V}{\operatorname{Var}}
\newcommand{\ind}{\mathbf1}\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\step}[1]{\par\smallskip\noindent\textbf{\color{accent}#1.}\enspace}
\allowdisplaybreaks[2]
\newcommand{\T}{\mathbb T}

\newcommand{\Var}{\operatorname{Var}}\newcommand{\one}{\mathbf 1}
\newcommand{\head}[1]{\step{#1}}
\newtheorem{cor}[thm]{Corollary}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{accent}{\thesection}}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{accent}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.4ex plus .6ex minus .3ex}{1ex}
\titlespacing*{\subsection}{0pt}{2ex plus .5ex minus .3ex}{.7ex}
\newcommand{\source}[2]{\href{https://arxiv.org/abs/#1}{#2}}

\newcommand{\EE}{\mathrm e^{\gamma_{\!E}}}
\newcommand{\calM}{\mathcal M}

\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\noindent{\color{ink}\fontsize{21}{25}\selectfont\bfseries
Local Edgeworth expansions and the mode\\
of reduced-residue counts\par}
\vspace{7pt}
\noindent{\large Giedrius Keraitis}\hfill{\small\sffamily Full primorial cutoff \quad / \quad v3.0.1}
\vspace{3pt}\par
\noindent{\color{accent}\rule{\linewidth}{.65pt}}\par

\begingroup\small
\noindent\textbf{Abstract.}
Let $S$ count the integers coprime to the product of the primes up to $h$ in a uniformly translated interval of length $h$ over a full period.
For every fixed $a>0$ we give a Gaussian times a finite Hermite polynomial that approximates each lattice mass with error $O_a(\sigma^{-1}h^{-a})$ and has summed absolute error $O_a(h^{-a})$, where $\sigma^2=\V S$. Its coefficients use finitely many exact standardized cumulants, with a degree bound depending only on $a$. We also determine where the masses at the two integers adjacent to the mean exchange order. With $\mu=\E S$ and $u=\EE$, the mode is the nearest integer to $\mu-b$ away from a shrinking transition interval, where $b=(u-3/2)^2/(2u(u-1))=0.028394458\ldots$ and $\gamma_E$ is Euler's constant. The lengths for which rounding the mean fails have natural density $b$. We derive this result separately by differencing the Fourier inversion before taking absolute values. The arithmetic constant uses the third singular-series moment of de la Bret\`eche. The local expansion itself is independent of that input.
\par\medskip
\noindent\textbf{Keywords.} Reduced residues, short intervals, local limit theorem, cumulants, lattice modes.
\par\endgroup

\section{Two questions about one sieve}\label{intro}
For each integer $h\ge3$ let $q=\prod_{p\le h}p$ and choose $n$ uniformly modulo $q$. Write
\[
 S=\sum_{i=1}^{h}\ind_{(n+i,q)=1},\quad
 \mu=h\varphi(q)/q,\quad \sigma^2=\V S,\quad Y=(S-\mu)/\sigma,\quad
 \Delta=1/\sigma .
\]
We work for sufficiently large $h$. Set $x_j=(j-\mu)\Delta$, $p_h(j)=\Prob(S=j)$ and
$\kappa_r=\kappa_r(Y)$, with $\gamma=\kappa_3$. Let $\phi,\Phi$ be the standard normal density and distribution function. We use $H_r\phi=(-1)^r\phi^{(r)}$. Throughout, $L=\log h$, $B=\log L$, and $\chi(t)=\E e^{itY}$.
The count has independent forbidden residues at the different primes, but the survival indicators of the $h$ positions are dependent.

How accurately can one approximate all the masses at once? And which integer is most likely? The first question asks for absolute errors of arbitrary fixed power size. The second requires a signed comparison between probabilities at consecutive integers.

\subsection{Local approximation to any fixed precision}
Given $a>0$, set $T=\lceil a\rceil+2$ and $J=600T$. Form the polynomial
\begin{equation}\label{poly}
 P_{a,h}(x)=\sum_{d=0}^{J} c_d H_d(x),\qquad
 c_d=[z^d]\exp\left(\sum_{r=3}^{J}\frac{\kappa_r z^r}{r!}\right).
\end{equation}
Only terms of total degree at most $J$ are needed. For example, $c_0=1$, $c_1=c_2=0$, $c_3=\gamma/6$, $c_4=\kappa_4/24$ and $c_6=\kappa_6/720+\gamma^2/72$.
\begin{thm}[Local and summed errors]\label{all}
For every fixed $a>0$, let $r_j=p_h(j)-\Delta\phi(x_j)P_{a,h}(x_j)$. Then
\[
 \sigma\sup_{j\in\Z}|r_j|+\sum_{j\in\Z}|r_j|\ll_a h^{-a}.
\]
In particular the cumulative sum of the approximating masses up to any real threshold has error $O_a(h^{-a})$, uniformly in that threshold.
\end{thm}

The bound on the degree is chosen for convenience. The polynomial can depend on $h$ through the exact cumulants. Each fixed coefficient has a finite arithmetic definition, since
\[
 \E(S)_r=\sum_{1\le i_1,\ldots,i_r\le h}^{\rm distinct}
 \prod_{p\le h}\left(1-\frac{\#\{i_k\bmod p:1\le k\le r\}}p\right)
\]
where the numerator counts distinct residue classes and $(S)_r$ denotes a falling factorial. The formula follows by conditioning at each prime. This is an existence and approximation result. Computing large degrees from these sums may be expensive. The theorem supplies neither a fixed polynomial valid for all precisions nor uniform constants as $a$ increases.

\subsection{Which integer is most likely?}
Let $\gamma_E$ denote Euler's constant. Define
\begin{equation}\label{const}
 u=\EE,\qquad b=\frac{(u-3/2)^2}{2u(u-1)}=0.02839445805\ldots,\qquad
 \tau=\tfrac12+b,\qquad R_h=\frac{1+(\log\log h)^{12}}{\log h}.
\end{equation}
Use $\calM_h=\arg\max_{j\in\Z}p_h(j)$, $m=\lfloor\mu\rfloor$, $f=\{\mu\}$ and $n_h=\lfloor\mu+1/2\rfloor$ (rounding halves up).
\begin{thm}[Mode and rounding]\label{modethm}
For all sufficiently large $h$, $\calM_h\subseteq\{m,m+1\}$, and
\begin{equation}\label{contrast}
 \frac{p_h(m+1)-p_h(m)}{\phi(0)\Delta^3}=f-\tau+O(R_h).
\end{equation}
Thus for an absolute $C$ the mode is uniquely $m$ if $f<\tau-CR_h$, and uniquely $m+1$ if $f>\tau+CR_h$. For $X\to\infty$,
\begin{equation}\label{density}
 \#\{3\le h\le X:n_h\notin\calM_h\}
   =bX+O\left(X\,\frac{1+(\log\log X)^{12}}{\log X}\right).
\end{equation}
Ties for the maximum have density zero.
\end{thm}
The density is over the integer lengths $h$. The random translation has already been averaged out in each mass. For instance, along a sequence with $f\to0.51$, the more probable integer is eventually the lower one, even though rounding the mean gives the higher one. No assertion about a tie or its absence is made inside the shrinking transition interval. The rate in \eqref{density} is asymptotic and can be very slow.

\begin{cor}[Central shape]\label{shape}
For each fixed $C>0$, uniformly for $|x_j|\le C\sqrt{\log h}$,
\[
 p_h(j)\sim\Delta\phi(x_j),\qquad
 \log\frac{p_h(j)^2}{p_h(j-1)p_h(j+1)}=\Delta^2(1+o(1)).
\]
In particular the masses are positive and strictly log-concave throughout this range for sufficiently large $h$.
\end{cor}

\subsection{Relation to earlier work}
The mean square and moment methods of Hausman--Shapiro, Montgomery--Vaughan and Montgomery--Soundararajan \cite{hs,mv,ms} lead to Gaussian approximation. Bloom and Kuperberg \cite{bk} obtain bounds on fixed odd moments. The expansion of a lattice law involves additional periodic terms when summed at a moving endpoint \cite{km,dh}. The exact lattice sums in Theorem~\ref{all} retain all these endpoint effects. In particular, they are compatible with the order-$\Delta^2$ obstruction for the specific first periodic correction in \cite[Proposition 7$'$]{old}. A recent manuscript \cite{local} gives a qualitative local limit under a more general condition on the modulus, including all fixed positive power cutoffs. The present estimates concern the single cutoff $h$.

Version 2.3 \cite{old} proved an absolute error $O_\varepsilon(h^{-3/2+\varepsilon})$ at a point with the third and fourth cumulants. That error can mask the sign of a difference of size $\Delta^3$. Sections~\ref{fourier}--\ref{cost} give the underlying arithmetic estimates from that version, with the number of unrestricted factors now an arbitrary fixed constant. Sections~\ref{rectangle}--\ref{invert} choose the two truncation orders for a prescribed precision and bound the whole frequency interval. Section~\ref{mode} uses only the low-degree Fourier comparison plus a separate arithmetic input, and Section~\ref{lengths} counts the lengths. The argument does not address counts of primes or translates taken over a short part of a period.

\section{Fourier expansion and two projections}\label{fourier}
For $d\mid q$ let $P_d$ be conditional expectation given $n\bmod d$. Define
\[
 S_d=\sum_{j=1}^h\ind_{(n+j,d)=1},\qquad L_d=d/\varphi(d),\qquad Z_d=L_dS_d-h.
\]

In particular $S=S_q$, $\mu=h/L_q$, $V=\E Z_q^2=L_q^2\sigma^2$ and $Y=Z_q/\sqrt V$. Set $M_0=\prod_{p\le h^{1/10}}p$. Write $\mu_{\rm Mob}$ for the M\"obius function.
Write $e(v)=\exp(2\pi i v)$ and $E_h(v)=\sum_{j=1}^h e(jv)$. Frequencies lie in $\frac1q\Z/\Z$. A nonzero frequency $\alpha$ has reduced denominator $d=d(\alpha)>1$ and a unique representation $\sum_{p\mid q}\alpha_p/p$ modulo one with $\alpha_p\in\Z/p\Z$. Its nonzero digits occur at the primes dividing $d$. For $\mathcal N=\sqrt V$ or $\sqrt{hL}$ set
\[
 b_\alpha=\frac{\mu_{\rm Mob}(d)E_h(\alpha)}{\varphi(d)\mathcal N},\qquad
 \frac{Z_a}{\mathcal N}=\sum_{d(\alpha)\mid a} b_\alpha e(n\alpha)\qquad(a\mid q).
\]
Here and below the zero frequency is omitted in sums of $b_\alpha$. Indeed the normalized coprimality indicator at $p$ has constant coefficient one and all other coefficients $-1/(p-1)$. Multiplication by the Chinese remainder theorem (CRT) proves the formula and $P_aZ_q=Z_a$.
\begin{lem}\label{var}
We have $V\asymp hL$ and, for every prime $r\mid q$ and either normalization,
\begin{equation}\label{mass}
 \sum_\alpha |b_\alpha|^2\ll1,\quad
 \max_\alpha |b_\alpha|\ll\sqrt{L/h},\quad
 S_r^*:=\sum_{\alpha_r\ne0}|b_\alpha|^2\ll 1/r .
\end{equation}
\end{lem}
\begin{proof}
For $d>1$,
\[
 \sum_{\substack{a\bmod d\\(a,d)=1}}|E_h(a/d)|^2\ll\min(d^2,hd).
\]
The first bound follows from the geometric series and summing inverse squares. For the second, remove complete periods before using orthogonality. By Mertens' product theorem,
$\prod_{p\le h}(1+p/(p-1)^2)\ll L$. Parseval gives $V\ll hL$. Requiring $r\mid d$ extracts a factor $O(1/r)$.

For the lower bound expand the square by differences. The Ramanujan sum for squarefree $d$ has absolute value at most $(d,k)$ at difference $k$, by factoring over primes. Since $\sum_{k\le h}(d,k)\le hd_2(d)$, where $d_2$ counts divisors, the reduced square sum is $h\varphi(d)+O(h^2d_2(d))$. Take $d=bpr$, $b\mid M_0$ and $h^{7/10}<p<r\le h^{9/10}$. These denominators are distinct, and the relative error is $O(hL d^{-9/10})=o(1)$ by $d_2(d)\ll d^{1/10}$ and $d/\varphi(d)\ll L$. Their contribution to $V$ is at least a constant times
\[
 h\sum_{b\mid M_0}\frac1{\varphi(b)}
 \sum_{h^{7/10}<p<r\le h^{9/10}}\frac1{(p-1)(r-1)}\asymp hL,
\]
as the first sum is $L_{M_0}$ and the second tends to $\tfrac12\log^2(9/7)$. Finally $|E_h(\alpha)|\ll d$ gives the maximum in \eqref{mass}.
\end{proof}

Thus $\Delta\asymp\sqrt{L/h}$ by Mertens' theorem. We take $\mathcal N=\sqrt V$ unless otherwise specified, with $d_\alpha=d(\alpha)$ and $\omega(d)$ the number of distinct prime divisors. We write $\T=\R/\Z$.
\head{Separation by number of prime factors} For a fixed target $a>0$, set $T=\lceil a\rceil+2$, $J=600T$ and take
\[
 \delta=10^{-4},\quad M=80000(T+1),\quad F=2M,\quad
 m_0=\lfloor\delta L/\log L\rfloor .
\]
Write $Y=A+D$, retaining $\omega(d_\alpha)\le m_0$ in $A$ and the remaining frequencies in $D$. In particular $M>J$ and $M\delta/8=T+1$. Both $A$ and $D$ are real and centered by symmetry, and $\E AD=0$. With $z=L/(\log L)^2$ and $z>1$,
\begin{equation}\label{tail}
 \E D^2\ll L^{-1} z^{-m_0}\prod_{p\le h}
 \left(1+\frac{zp}{(p-1)^2}\right)
 \le h^{-\delta+o(1)}\le h^{-\delta/2}.
\end{equation}
Here the logarithm of the product is $O(z\log L)=o(L)$. This variance alone is too weak to discard $D$ at lattice precision. We retain all powers below $M$ in the second variable.

\section{Cuts forced by a joint cumulant}\label{cuts}
An ordered tuple of nonzero frequencies is a resonance if its sum is zero modulo one. It is indecomposable if no proper nonempty subtuple sums to zero. Write $\nu_k$ for the sum of $\prod_i|b_{\alpha_i}|$ over indecomposable resonances of length $k$. Every resonance partitions into indecomposable blocks, possibly in several ways. A block of size two is a pair.
For ordered nonzero frequencies $\alpha_1,\ldots,\alpha_k$, let $C$ denote the joint cumulant of $e(n\alpha_i)$. Equivalently $C$ is the coefficient of $\prod_i v_i$ in the formal logarithm of
\[
 \mathcal F(v)=\sum_{B\subseteq[k]}\one_{\sum_{i\in B}\alpha_i=0}\prod_{i\in B}v_i .
\]
The partition formula weights each zero-sum partition $\pi$ by $(-1)^{|\pi|-1}(|\pi|-1)!$. Thus $|C|\le k^{2k}$, and $C\ne0$ requires total sum zero. Repeated frequencies have distinct labels.

\head{Crossing lemma} If $C\ne0$, every nontrivial cut $R,R^c$ is crossed by a minimal nonempty zero subsum. Otherwise every zero subset, being partitionable into minimal zero subsets, splits into two zero subsets on the two sides. Conversely any two such subsets have zero union. Then $\mathcal F=\mathcal F_R\mathcal F_{R^c}$, and the full coefficient in $\log\mathcal F$ is zero. This argument includes cuts of zero subtotal.

For instance the tuple $(1,1,5,5)/6$ has two pairings and $C=1-2=-1$. A cut consisting of one opposite pair on either side has zero subtotal on both sides. A different pairing crosses it. An indecomposable tuple always has $C=1$.

\head{Direction of the implication} Crossing every nontrivial cut is necessary for $C\ne0$. It is not sufficient. For the labelled tuple $(1,1,2,2,4,5,6)/7$, the minimal zero triples with values $(1,1,5)$ and $(1,2,4)$, together with the pairs $(1,6)$ and $(2,5)$, connect all seven positions. Thus all $63$ unoriented cuts are crossed. Yet the numbers of zero-sum partitions into one, two and three blocks are $1,9,4$, respectively, so $C=1-9+2\cdot4=0$. We use only the necessary condition.
\head{Scales} Use distance to zero in $\T$. Take the innermost bin $\|\alpha_i\|\le1/h$ and dyadic bins above it, with upper endpoint $h^{-s_i}$, clipping at one. Within this ordering argument $x_i$ denotes a logarithmic denominator. Then $0\le s_i\le1$, $|E_h(\alpha_i)|\ll h^{s_i}$, and $x_i=\log_h d_{\alpha_i}\ge s_i$. Put $T_p=\{i:p\mid d_{\alpha_i}\}$ and
\[
 z_T=\sum_{p:T_p=T}\log_h p\quad(T\ne\varnothing),\qquad
 b(R)=\sum_{T:\,T\cap R\ne\varnothing,\ T\cap R^c\ne\varnothing}z_T .
\]
For a tuple with $C\ne0$, there are no active singleton prime supports. For a minimal crossing zero subset $B$, the sum over $B\cap R$ is nonzero. Its denominator divides the product of crossing primes since the other digits cancel on $B$ or are absent. Its distance to zero is at most $kh^{-\min_{i\in R}s_i}$. The same holds on the other side. With $\eta=\log_h k$,
\begin{equation}\label{cut}
 b(R)\ge\max\{\min_{i\in R}s_i,\min_{i\in R^c}s_i\}-\eta.
\end{equation}

\head{Order and loss} In a chosen permutation let $\mathcal J$ denote the set of slots later than $i$. Put
\[
 c_i(\mathcal J)=\sum_{T\ni i} z_T
 \left(\one_{T\cap \mathcal J\ne\varnothing}+
 \one_{T\setminus\{i\}\subseteq \mathcal J}\right),
 \qquad \ell_i=(s_i-c_i(\mathcal J))_+ .
\]
Then $c_i+c_i^{\rm rev}=2x_i$ by reversing the order. The first loss vanishes and the last equals its scale. For a prefix $R$,
\begin{equation}\label{cross}
 \sum_{i\in R}c_i(R^c)\ge2 b(R).
\end{equation}
Each crossing support contributes twice when it has just one vertex left in $R$ and at least twice otherwise. In \eqref{cross} all candidates use the same fixed suffix.

\head{Hypotheses for Lemmas~\ref{linlem} and~\ref{fixedloss}} Both lemmas apply to tuples of nonzero frequencies with $C\ne0$. More generally, assume $0\le s_i\le1$, $z_T\ge0$ for every nonempty $T$, $z_{\{i\}}=0$, $x_i=\sum_{T\ni i}z_T\ge s_i$, and \eqref{cut} for every nonempty proper subset. These hypotheses suffice for both proofs. For example, take four vertices with $s_i=1$ and only two nonzero weights $z_{\{1,2\}}=z_{\{3,4\}}=1$. The cut separating the pairs violates \eqref{cut} for large $h$. In each of the $24$ orders the later endpoint of each pair loses one, so the total loss is two. The cut hypothesis cannot simply be dropped.

\subsection{An order with a linear saving}
\begin{lem}\label{linlem}
Under the hypotheses above, for $3\le k\le L^4$ and sufficiently large $h$, some order has
\begin{equation}\label{linear}
 \sum_i\ell_i\le (1/2-1/194)k .
\end{equation}

\end{lem}
\begin{proof}
Call $i$ exceptional if $s_i\ge3/4$ and $x_i-z_{\{i,j\}}<1/4$ for some $j$. Its unique such pair weighs more than $1/2$. Its partner cannot be exceptional. A different heavy partner would violate the residual bound, while two mutual exceptional vertices would have $b(\{i,j\})<1/2$, contrary to \eqref{cut} since $\eta<1/4$. Let $y_*$ be the proportion of nonexceptional vertices. Place all exceptional vertices first. Each has $c_i>1$ and the remaining loss is at most $y_* k$.
Now take a uniform permutation. Put $m_i=\min(s_i,c_i,c_i^{\rm rev})$. Since $x_i\ge s_i$, opposite losses sum to $s_i-m_i$, so $2\E\ell_i=s_i-\E m_i$. For each nonexceptional vertex we claim $1-s_i+\E m_i\ge1/48$. This holds for $s_i<3/4$. If incident supports of size at least three weigh at least $1/8$, select subweights totaling $1/8$. Each such support has neighbors on both sides with probability at least $1/3$. The sum of straddling subweights is at most $m_i$, giving $\E m_i\ge1/24$.
Otherwise pair mass exceeds $5/8$, with at least $1/8$ outside any one partner. Split the partners into two groups each of mass at least $1/16$. Take one large partner if available, else accumulate to $1/16$ with overshoot below $1/16$. Select subweights totaling $1/16$ in each group. Let $P$ be the fraction of the first after $i$ and $Q$ the fraction of the second before $i$. Then $m_i\ge PQ/8$ and $\E PQ=1/6$ by relative ordering of three distinct vertices. Indeed $c_i\ge P/8$ and $c_i^{\rm rev}\ge Q/8$. The expectation follows by expanding the product of the two weighted fractions. We obtain average expected loss per slot at most $1/2-y_*/96$. Taking the better bound gives
\[
 \min\{y_*,1/2-y_*/96\}\le48/97=1/2-1/194 .
\]
\end{proof}
\subsection{Sharper savings at fixed orders}
\begin{lem}\label{fixedloss}
Under the same hypotheses as Lemma~\ref{linlem}, for each fixed $k\ge3$ an order exists with $\sum_i\ell_i\le k/2-\lambda_k+O_k(\eta)$, where
\[
 \lambda_k=\begin{cases}
 1/2 & k=3,\\
 2/3 & k=4,\\
 1 & k\ge5 .
 \end{cases}
\]
For every $k\ge5$ and $0\le\eta<1/2$ the bound holds in the uniform form $\sum_i\ell_i\le k/2-1+3\eta/2$.
\end{lem}
\begin{proof}
For a vertex with positive loss, $c_i<s_i\le x_i$ implies $c_i^{\rm rev}>s_i$. Thus the positive-loss sets of opposite orders are disjoint. With three vertices one orientation has at most one positive loss, which is at most one.

\head{Four vertices} Let $s_*=\min_i s_i$. Place a minimizing vertex last and repeatedly prepend a vertex of largest $c_i$ against the current suffix. When $t$ vertices remain, \eqref{cross} and \eqref{cut} give a selected mass of at least $2(s_*-\eta)_+/t$. If either orientation has at most one positive loss, use it. Otherwise each has two. In the greedy order the last vertex costs $s_*$ and the other positive loss occurs at $t\le3$, giving
\[
 \sum_i\ell_i\le s_*+1-\tfrac23(s_*-\eta)_+
 \le 1+\tfrac13s_*+\tfrac23\eta\le \tfrac43+\tfrac23\eta .
\]
In the cut relaxation the complete graph on four vertices with all edge weights $1/3$ and all scales one has losses summing to $4/3$ in every order. Thus an improvement at order four requires more information about the frequencies or their signs.
\head{Orders at least five} Let $k\ge5$ and $0\le\eta<1/2$. For $\mathcal J\subseteq[k]$ write $b(\mathcal J)$ for the crossing weight of the cut $\mathcal J,\mathcal J^c$, with $b(\varnothing)=b([k])=0$. Let $i\notin \mathcal J$. An incident support $T\ni i$ has all its other vertices outside $\mathcal J$, on both sides, or inside $\mathcal J$. Adding $i$ to $\mathcal J$ changes its crossing weight by $+z_T$, $0$ or $-z_T$, while its contribution to $c_i(\mathcal J)$ is $0$, $z_T$ or $2z_T$. Supports avoiding $i$ are unaffected. Hence we have the increment identity
\[
 b(\mathcal J\cup\{i\})-b(\mathcal J)=x_i-c_i(\mathcal J).
\]
Build an order from the right. Place last a vertex of minimum scale $s_*=\min_i s_i$. Its loss is $s_*$. When $t$ vertices remain, for $t=k-1,\ldots,1$, prepend one of least loss against the current suffix $\mathcal J$. Write $\ell^{(t)}$ for this loss, $\beta_t=1-\ell^{(t)}$ and $A_*=1+s_*-2\eta>0$. Call step $t$ positive if $\ell^{(t)}>0$. The first vertex of the order has $c_i=2x_i\ge2s_i$, so step one is never positive.

At a positive step every remaining vertex has positive loss. With $r\ge s_*$ the least remaining scale, \eqref{cross}, $s_j\le1$ and \eqref{cut} for the remaining side give
\[
 t\,\ell^{(t)}\le t-1+r-2b(\mathcal J)\le t-1+r-2(r-\eta),\qquad
 t\beta_t\ge 1+r-2\eta\ge A_* .
\]
If steps $t$ and $t-1$ are both positive then $t\ge3$. Let $i$ be the vertex chosen at step $t$ and $\mathcal J'=\mathcal J\cup\{i\}$. By the increment identity and $x_i\ge s_i$, $b(\mathcal J')\ge b(\mathcal J)+\ell^{(t)}$, while $b(\mathcal J)\ge s_*-\eta$ by \eqref{cut}. Averaging at step $t-1$ with $s_j\le1$ gives $(t-1)\beta_{t-1}\ge2b(\mathcal J')\ge2(s_*-\eta+1-\beta_t)\ge2(A_*-\beta_t)$. Since $(t-3)/(t-1)\ge0$, we obtain the two-step bound
\[
 \beta_t+\beta_{t-1}\ge\frac{t-3}{t-1}\beta_t+\frac{2A_*}{t-1}\ge\frac{3A_*}{t}.
\]
Write $k=2a+1+\epsilon$ with $\epsilon\in\{0,1\}$ and $a\ge2$, and let $r_+$ count the positive steps. The greedy order costs $s_*+\sum(1-\beta_t)$ over the positive steps.

If $r_+\ge a+1$, use the reverse order. The old last vertex becomes first and has loss zero. At a vertex with positive loss $c_i<s_i$, so $c_i^{\rm rev}=2x_i-c_i>s_i$ and its new loss is zero. The cost is at most $k-1-r_+\le a+\epsilon-1\le k/2-1$. If $r_+\le a-2$ the cost is at most $s_*+a-2\le k/2-1$. If $r_+=a-1$ and $\epsilon=1$ it is at most $a=k/2-1$. If $r_+=a-1$ and $\epsilon=0$, every positive step has $t\le2a$, and the bound $\beta_t\ge A_*/t$ gives cost at most
\[
 s_*+a-1-\frac{a-1}{2a}A_*\le s_*+a-1-\frac{A_*}4\le a-\frac12+\frac\eta2 .
\]

Suppose $r_+=a$. Scan the steps in decreasing order of $t$. At a positive step, pair it with the immediately following step if that step is positive and still unused. Otherwise record a singleton. Skip zero steps and steps already paired. Consecutive block starts differ by at least two, so with $p$ pairs there are $a-2p$ singletons and $a-p$ starts, the $j$-th with $t\le2(a-j)+\epsilon$ for $0\le j<a-p$. By the two-step bound and the single-step bound, a pair saves at least $3A_*/t$ and a singleton $A_*/t$ at its start $t$. The lower bounds $1/(2(a-j)+\epsilon)$ for the reciprocals increase with $j$. Their weighted sum is smallest when the weights three come first. Using $1/(2n+\epsilon)\ge(2/(2+\epsilon))/(2n)$ for $n\ge1$, the saving is at least $2A_*\Theta(a,p)/(2+\epsilon)$, where $\mathcal H_n=\sum_{l=1}^n1/l$, $\mathcal H_0=0$, and
\[
 \Theta(a,p)=\frac12\Big(3\sum_{j=0}^{p-1}\frac1{a-j}+\sum_{j=p}^{a-p-1}\frac1{a-j}\Big)=\frac12\big(3\mathcal H_a-2\mathcal H_{a-p}-\mathcal H_p\big).
\]
We claim $\Theta(a,p)\ge3/4$ for $0\le2p\le a$. Both cases at $a=2$ are equalities. For $a\ge3$ compare with $\Theta(a-1,p)$ when $3p\le a$ and with $\Theta(a-1,p-1)$ otherwise. The selected predecessor is admissible in each case. Twice the differences are $3/a-2/(a-p)\ge0$ and $3/a-1/p>0$ respectively, and induction proves the claim. The cost is therefore at most $s_*+a-3A_*/4\le a-1/2+3\eta/2$ for odd $k$ and at most $s_*+a-A_*/2\le a+\eta$ for even $k$. In every case $\sum_i\ell_i\le k/2-1+3\eta/2$.

In the relaxed cut system, the complete graph on five vertices with all edge weights $1/4$ and all $s_i=1$ has loss $3/2$ in every order. The unit saving is therefore attained at order five in the relaxation. 

\end{proof}
\section{Summing the Fourier tuples}\label{cost}
Let $\kappa_{ij}$ be the mixed cumulant of $i$ copies of $A$ and $j$ copies of $D$. Our convention is
\[
 \kappa_{ij}=i!j![z^iw^j]\log\E\exp(zA+wD).
\]
Here the logarithm is formal. Taking a square-free coefficient in separate variables for each copy gives the partition formula of Section~\ref{cuts} by expanding the logarithm. This also proves multilinearity. Exponentiating gives the inverse formula for moments as sums over partitions of products of cumulants.
\begin{prop}\label{count}
For any fixed $F$ and $k=i+j$ the following bounds hold for sufficiently large $h$ (depending on $F$).
\begin{align}
 |\kappa_{ij}|&\le h^{-k/600} &&(3\le k\le L^4,\ j\le F),\label{kum}\\
 \nu_k+|\kappa_{ij}|&\le h^{-\lambda_k}\exp(O_k(L/B)) &&(k\ge3\text{ fixed}).\label{kumfix}
\end{align}
The fixed-order bound on a joint cumulant holds also for any $k$ Fourier projections with coefficient moduli bounded by $|b_\alpha|$, using either normalization in Lemma~\ref{var}.
\end{prop}
\begin{proof}
We give the summation details because uniformity in $k$ is essential. By multilinearity the summand is $C\prod b_{\alpha_l}$. For $\nu_k$ take absolute values on the subset with indecomposable support. Drop zero cumulants first. Cover the rest by the orders of Section~\ref{cuts}, dyadic bins and losses rounded up on a mesh of width $1/L$ at nonfinal slots. The last bin already fixes $\ell_{\rm last}=s_{\rm last}$, which we leave unrounded. These parameters are frozen before bounding any sum. Here we take $h$ large enough that $L>1$. The cost of the cover and of $|C|$ together is at most $k!k^{2k}(C_0 L)^{2k}$.

\head{Labels} The $i$ slots of $A$ are charged, each having at most $m_0$ active primes. The other slots are free. Put $\lambda=2^{-F-2}/k$. Insert a factor $\lambda$ per charged incidence, at a total removal cost of at most $\lambda^{-m_0 k}$. At a prime's first occurrence choose its whole support. With $f$ free and $b$ charged later slots the sum of its possible label weights is
\[
 \lambda^{\one_{\text{charged first}}}\big(2^f(1+\lambda)^b-1\big).
\]
It is at most one at a charged first occurrence and at most $2^{F+1}$ at a free first occurrence. We may drop the incidence cap after inserting the weights. For \eqref{kumfix} and fixed $k$ use no weights, bounding the number of labels by $2^k$.

\head{Slot estimate} Fix all earlier choices. At the present slot let $U$ be the product of primes present earlier and later at this slot, $W$ the product of primes first used here. Every last occurrence gives a fixed digit by local cancellation. If it is invalid discard the history. The other digits give one reduced fraction of denominator $UW$ translated by a fixed shift. For $UW=1$ use the zero fraction. The shift and $U$ do not depend on $W$. Charge each prime twice at first occurrence, once at each intermediate occurrence and zero times at its last. This accounts exactly for all denominator factors. The slot cost before the numerator and the constraint at a nonfinal slot are
\[
 \frac1{\varphi(U)\varphi(W)^2},\qquad
 UW^2=h^{c_i}\ge T_0=\max(1,h^{s_i-\ell'_i}),
\]
where $\ell'_i$ is the rounded loss (slot indices here are local). Label multiplicity with weights at a given $W$ is at most $\xi^{\omega(W)}$ with $\xi=1$ or $2^{F+1}$, or $2^k$ for fixed order. The fraction specifies all unforced digits at this step by CRT. Future choices may depend on the labels, but the next estimates are uniform over histories.

For a fixed history the shift is common. Distinct $W$ give distinct points modulo one because the unshifted fractions are reduced and have unique denominators $UW$, including denominator one for zero. For $G\le W<2G$, $W\le h$, distinct fractions have circular separation at least $1/(4UG^2)$ because $U$ is common. Their number in the shifted bin is $O(1+UG^2h^{-s_i})$. A nonempty range has $UG^2\ge T_0/4$. For divisors $d\mid q$, $d/\varphi(d)\ll L$. Summing dyadically, the cost is at most
\[
 C_1 L^4(h^{-s_i}+T_0^{-1})\max_{W\le h}\xi^{\omega(W)}.
\]
For $W>h$ there are $O(h^{-s_i}UW)$ points for each $W$. Their aggregate cost is at most
\[
 C_2 h^{-s_i}L\prod_{p\le h}\left(1+\frac{\xi p}{(p-1)^2}\right)
 \ll_\xi h^{-s_i}L^{\xi+1}.
\]
The maximum in the first estimate is $\exp(O_\xi(L/\log L))$ by $\omega(W)!\le W$. Including the numerator, the cost per slot is at most $C_3 L^5 h^{\ell'_i}$ for $\xi=1$ and $h^{\ell'_i+o_\xi(1)}$ for fixed $\xi>1$. The last slot has no new primes, is forced and costs $O(h^{s_{\rm last}})$. Multiply the uniform bounds by backward induction, using the bound on the remaining subtree before summing a slot. The denominators and labels have each been paid for once.

\head{Uniformity check} Rounding costs at most $e^k$. For large orders, only up to $F$ slots require the estimate for $\xi>1$. Here $F$ is enormous but fixed before $h\to\infty$. The factor they add is $h^{o_F(1)}$. Normalization contributes $V^{-k/2}\le C_4^k h^{-k/2}$. The logarithm of all cover, combinatorial and polylogarithmic costs, excluding label removal, is
\[
 O(k\log(kL))+o_F(L)=o(kL)
\]
uniformly for $3\le k\le L^4$. The logarithm of label removal is bounded by
\[
 k m_0\big(\log k+(F+2)\log2\big)\le(4\delta+o_F(1))kL.
\]

More explicitly, the extra logarithmic cost of the free slots is at most
\[
 O\big(F(F+1)L/B+F\,2^{F+1}(B+1)\big)=o_F(L).
\]
The two terms come respectively from $\omega(W)\ll L/B$ for $W\le h$ and $\log(1+t)\le t$ in the Euler product for $W>h$. The parameter $F$ is fixed before the limit, after choosing the precision. For example, $a=1$ in Theorem~\ref{all} gives $F=640\,000$. The term $F2^{F+1}(B+1)$ is absorbed into $o_F(L)$ here with $F$ fixed. This estimate gives no usable numerical onset for the asymptotic law. Since $1/194-4\delta>1/600$, \eqref{linear} gives \eqref{kum}. For fixed $k$ use Lemma~\ref{fixedloss} with all slots free and $\xi=2^k$. All additional factors then cost $\exp(O_k(L/B))$, proving \eqref{kumfix}.

\head{Explicit dependence on the number of free slots} Let $j$ be the actual number of free slots. For the growing-order estimate we may repeat the weighting with $\lambda=2^{-j-2}/k$. Each charged slot has at most $m_0$ incidences, so the removal cost is at most $\lambda^{-m_0(k-j)}$. Since $(1+\lambda)^k\le e^{1/4}$, the sum of label weights for one new prime is at most one at a charged first slot and at most $2^{j+1}$ at a free first slot. At a charged slot the cost including the numerator is at most $CL^5h^{\ell_i'}$. At a free slot one may multiply this bound by $\exp\big(4(j+1)(\log2)L/B+2^{j+1}(B+C)\big)$, using $\omega(W)\le4L/B$ for $W\le h$ and $\sum_{p\le h}p/(p-1)^2\le B+C$ in the Euler product for larger $W$. All constants here are absolute. For $\kappa_{ij}\ne0$ this gives
\begin{align*}
 \frac{\log|\kappa_{ij}|}{kL}
 \le{}& -\frac1{194}+O\Big(\frac{1+B}{L}\Big)
 +\delta\Big(1-\frac jk\Big)\frac{\log k+(j+2)\log2}{B}\\
 &+\frac jk\Big(\frac{4(j+1)\log2}{B}+\frac{2^{j+1}(B+C)}{L}\Big).
\end{align*}
As $j\le\min(k,F)$ and $\log k\le4B$, the right side is at most $-1/194+4\delta+o_F(1)$ uniformly, with $F$ fixed before the limit. Since $1/194-4\delta>1/600$, a single threshold suffices for all indices in \eqref{kum}.
\end{proof}
In particular $|\gamma|\le h^{-1/2+o(1)}$. If the modulus is any squarefree product of primes up to $h^C$ for fixed $C>0$, the same fixed-order argument with the unnormalized coefficients $\mu_{\rm Mob}(d)E_h(\alpha)/\varphi(d)$ bounds the absolute indecomposable sum by $h^{k/2-\lambda_k}\exp(O_{k,C}(L/B))$. Indeed $d/\varphi(d)\ll_C L$ and the sum of reciprocals of primes in the Euler product changes by $O_C(1)$. No variance lower bound is needed for this last version.
\head{Why the restrictions matter} Applying the free-slot estimate at every slot with $\xi=2^k$ when $k$ grows would invalidate the cost bound. We will use the large-order estimate only on the indicated rectangle and on the two one-variable axes within that budget.
\section{Rectangular moment matching}\label{rectangle}
Let $K>0$ be fixed. All estimates in this section may depend on $K$ and $T$. In this section $N$ denotes the truncation order for $A$ and $R_w$ the contour radius for $D$. All Fourier coefficients in $A,D$ still use the normalization $\sqrt V$.
Take $N=2\lceil L^3/2\rceil$. For sufficiently large $h$, $2N+2M\le L^4$. All mixed cumulants used below are in the range of Proposition~\ref{count} or of order at most two.

\head{Moment bounds} We have
\begin{equation}\label{mom}
 \|D\|_{2M}\ll_M h^{-\delta/4},
 \qquad \|A\|_{2N}\ll\sqrt N .
\end{equation}
For $D$, the singleton cumulant vanishes. The order-two one is at most $h^{-\delta/2}$ by \eqref{tail}. Every cumulant of order $3\le r\le2M$ is bounded by $h^{-r/600}\le h^{-r\delta/4}$. The moment-partition identity with fixed $2M$ gives the first assertion.

For $A$, form $P(z)=\sum_{r=2}^{2N}\kappa_{r0}z^r/r!$. On $|z|=\sqrt{2N}$ one has $\Re P(z)\le N+o(1)$ by \eqref{kum}, since $h^{-1/600}\sqrt{2N}=o(1)$ and $\Var A\le1$. Formal moment matching and Cauchy's inequality give
\[
 \E A^{2N}=(2N)![z^{2N}]\exp P(z)\le (2N)!(2N)^{-N}e^{N+o(1)} .
\]
This proves \eqref{mom}. Cauchy's inequality is applied to an exponential of a polynomial. No assertion about a complex zero-free region of the true characteristic function enters the argument.

\head{Rectangular matching} Put
\[
 Q(z,w)=\sum_{\substack{0\le i<N,\ 0\le j<M\\ i+j\ge2}}
       \frac{\kappa_{ij}}{i!j!}z^i w^j,\qquad G(z,w)=\exp Q(z,w).
\]
In the quotient by $(z^N,w^M)$, the exponential and logarithm of the appropriate nilpotent series are finite operations. Therefore
\[
 [z^iw^j]G=\E[A^iD^j]/(i!j!)\qquad(0\le i<N,\ 0\le j<M).
\]
Write $P_{N,M}$ for the Taylor polynomial on this rectangle. For real $|t|\le KL$ first expand $e^{itD}$ through $M-1$ against $e^{itA}$ of modulus one. The error is at most $|t|^M\E |D|^M/M!\le h^{-2(T+1)+o(1)}$, since $M\delta/4=2(T+1)$. Next expand $e^{itA}$ through $N-1$. By Cauchy--Schwarz the error is bounded by
\[
 \frac{|t|^N\|A\|_{2N}^N}{N!}
 \sum_{j<M}\frac{|t|^j\|D\|_{2M}^j}{j!}
 \ll (C_5 KL/\sqrt N)^N=o(h^{-2T-2}).
\]
Hence $\chi(t)=P_{N,M}(it,it)+O(h^{-2T})$ uniformly. The order of expansion keeps the factor of modulus one in the first estimate. The real-variable integral remainder yields the factorial denominators for both exponentials.

\head{Two radii} Take $R=\sqrt N$ and $R_w=h^{\delta/8}$. For $|z|\le R$ and $|w|\le R_w$, the sum of the absolute values of terms of $Q$ of degree at least three is bounded by
\[
 \sum_{r\ge3}\frac{(h^{-1/600}(R+R_w))^r}{r!}=o(1).
\]
The mixed quadratic coefficient vanishes exactly. The $w$-quadratic term has modulus at most $h^{-\delta/2}R_w^2/2=o(1)$. Thus
\begin{equation}\label{circles}
 \sup_{|z|=R,\,|w|=R_w}|G(z,w)|\le e^{N/2+o(1)},\qquad
 \sup_{|t|\le KL,\,|w|=R_w}|G(it,w)|\le e^{o(1)} .
\end{equation}
The second estimate uses the nonpositive real part of the $z$-quadratic term on the imaginary axis. In particular there is no $e^{N/2}$ loss in removing the $w$ tail.

First truncate $G(it,w)$ to $w$-degree below $M$ and evaluate at $w=it$. By the second estimate of \eqref{circles} the error is at most
\[
 e^{o(1)}\frac{(KL/R_w)^M}{1-KL/R_w}=h^{-T-1+o(1)}.
\]
Then discard all $z$-degrees at least $N$ in the retained columns. The product-circle Cauchy estimate gives error at most
\[
 e^{N/2+o(1)}\frac{(KL/R)^N}{(1-KL/R)(1-KL/R_w)}=o(h^{-2T-2}).
\]
This proves $\chi(t)=G(it,it)+O(h^{-T})$ for $|t|\le KL$.

\subsection{Truncating by total degree}\label{diag}
Set $U(z)=Q(z,z)-z^2/2$. For degrees below $\min(N,M)$ the rectangular identity gives $[z^r]U=\kappa_r/r!$ for $r\ge3$, by multilinearity. For higher degrees we need only a bound, even though some of the mixed terms are missing. From Proposition~\ref{count},
\[
 |[z^r]U|\le (2h^{-1/600})^r/r!\qquad(r\ge3).
\]
Here and below $h$ is sufficiently large that $N>J$. On $|z|=h^{1/600}$ this bounds $|U(z)|$ by $e^2$. Thus the coefficients of $\exp U$ satisfy
\begin{equation}\label{coefbound}
 |[z^d]\exp U|\le \exp(e^2)h^{-d/600}.
\end{equation}
The first $J+1$ coefficients are exactly $c_0,\ldots,c_J$ of \eqref{poly}. On $|t|\le KL$ the rest of the series is bounded by
\[
 \exp(e^2)\frac{(KLh^{-1/600})^{J+1}}{1-KLh^{-1/600}}=O_{T,K}(h^{-T}),
\]
since $(J+1)/600=T+1/600$. Consequently, with $E_J(t)=e^{-t^2/2}\sum_{d=0}^{J}c_d(it)^d$,
\begin{equation}\label{ct}
 \sup_{|t|\le KL}|\chi(t)-E_J(t)|\ll_{T,K}h^{-T}.
\end{equation}
The Cauchy estimate is for the exponential of a finite polynomial. We have used no analytic logarithm of the true characteristic function. Increasing $T$ changes $F$ and the threshold for Proposition~\ref{count}.

\subsection{A separate low-degree estimate}\label{low}
For the mode we only need the following consequence of the rectangular comparison, also obtained in \cite[Section 5]{old}. Put
\[
 g_4(x)=\phi(x)\left(1+\frac{\gamma H_3(x)}6+
                            \frac{\kappa_4 H_4(x)}{24}\right),\quad
 E_4(t)=e^{-t^2/2}\left(1+\frac{\gamma(it)^3}6+
                            \frac{\kappa_4(it)^4}{24}\right).
\]
In this formula the subscript $4$ denotes a truncation. For $|t|\le KL$ we have
\begin{equation}\label{small}
 \sup_{|t|\le KL}|\chi(t)-E_4(t)|\le h^{-1+o(1)} .
\end{equation}
Indeed, for $5\le r<600$ use \eqref{kumfix} with $\lambda_r=1$. The sum of degrees at least $600$ in $U(it)$ is bounded by $\sum_{r\ge600}(2KLh^{-1/600})^r/r!=h^{-1+o(1)}$. Finally
$|\gamma|\le h^{-1/2+o(1)}$ and $|\kappa_4|\le h^{-2/3+o(1)}$ by \eqref{kumfix}, so the error of linearizing the exponential of the cubic and quartic terms is at most $h^{-1+o(1)}$. This argument works with the original fixed $M=200000$, $F=400000$, since the rectangle error is then $O(h^{-2})$.

\section{Smoothing with the final primes}\label{smooth}
We show that for every fixed positive integer $r$,
\begin{equation}\label{smoothbound}
 |\chi(t)|\ll_r (L/h)^r+\exp(-ct^2/L),\qquad |t|\le\pi\sigma ,
\end{equation}
where $c>0$ is absolute.

Here $q$ is the full primorial. Condition on $n\bmod 2$. The odd candidates among $n+1,\ldots,n+h$ form a progression of step two and length $\ell=\lfloor h/2\rfloor$ or $\lceil h/2\rceil$. Multiplying by the inverse of two modulo the odd primes gives a uniformly translated consecutive interval of length $\ell$, since the other CRT coordinates are still uniform and independent.

Let $\mathcal G$ be the information consisting of parity and the residues at the odd primes up to $\ell$, with $\ell$ determined by parity. Write $s$ for the number of candidates left after these primes. For the products
$\alpha=\prod_{\ell<p\le h}(1-1/p)$ and $\beta=\prod_{\ell<p\le h}(1-2/p)$,
independence of the other residues gives $\E(S\mid\mathcal G)=\alpha s$.
By \eqref{kumfix} and the moment--cumulant identity, $\E |Y|^{2r}\ll_r1$ for every fixed $r$. Conditional Jensen and Markov therefore give
\begin{equation}\label{exception}
 \Prob\{|\alpha s-\mu|\ge \mu/2\}
 \le (2/\mu)^{2r}\E|S-\mu|^{2r}\ll_r (L/h)^r .
\end{equation}
We used $\sigma^2\asymp\mu\asymp h/L$. On the complementary event $s\asymp h/L$ as $\alpha\asymp1$. The use of a high fixed moment controls the exceptional probability over the entire inversion interval.

\head{One prime at a time} For $\ell<p\le h$ all positions are distinct modulo $p$. With $k$ current survivors the count drops by one with probability $k/p$. The probability generating polynomial changes by
\[
 F(z)\longmapsto F(z)+(1-z)F'(z)/p .
\]
Conditional on the initial $s$ the starting polynomial is $z^s$. The operation preserves nonpositive real roots. For distinct negative roots and positive leading coefficient the new signs at the roots are those of $F'$, giving a root in each gap. Since $p>\deg F$, comparison at minus infinity gives one more root to the left. Approximate repeated or zero roots by distinct negative roots and pass to the limit at fixed degree. Constants are unchanged. Factorizing and using $F(1)=1$ now represents the final count in law as a sum of independent Bernoulli variables conditional on $s$ and parity. See also \cite[Theorem 4.1]{tt} for the general characterization.

\head{Conditional variance} The probabilities of survival of one and two distinct candidates are $\alpha$ and $\beta$. Thus the conditional variance is
\[
 v_s=s\alpha(1-\alpha)+s(s-1)(\beta-\alpha^2).
\]
The prime number theorem on $(\ell,h]$ gives $1-\alpha\asymp1/L$, and
$0\le\alpha^2-\beta\le\sum_{\ell<p\le h}p^{-2}\ll 1/(hL)$ by telescoping the products. On the good event the positive term is $\gg h/L^2$ while the subtraction is $O(h/L^3)$. A Bernoulli factor of parameter $v$ at frequency $\theta$ has modulus at most $\exp(-2v(1-v)\sin^2(\theta/2))$. Combining these factors and using $|\sin(t/(2\sigma))|\ge |t|/(\pi\sigma)$ gives \eqref{smoothbound} after averaging over $\mathcal G$.

\section{Inversion and the central shape}\label{invert}
\begin{proof}[Proof of Theorem~\ref{all}]
The transform convention is $\widehat g(t)=\int_\R e^{itx}g(x)\,dx$. Repeated integration by parts gives $\widehat{H_d\phi}(t)=(it)^de^{-t^2/2}$. Fourier inversion on the lattice and on the line yields
\[
 \frac{2\pi r_j}{\Delta}=
 \int_{-\pi\sigma}^{\pi\sigma}\chi(t)e^{-itx_j}\,dt
 -\int_{\R}E_J(t)e^{-itx_j}\,dt .
\]
Choose $r=T+2$ in \eqref{smoothbound}, and then a fixed $K$ with $cK^2>T+2$. The integral of $|\chi|$ for $KL<|t|\le\pi\sigma$ is
$O_T(\sigma (L/h)^{T+2}+\sqrt L\,h^{-cK^2})=O_T(h^{-T})$.
By \eqref{coefbound}, the integral of $|E_J|$ for $|t|>KL$ decays faster than any power of $h$. On the central interval \eqref{ct} costs $O_{T,K}(L h^{-T})$. Thus $\sigma\sup_j|r_j|\ll_a Lh^{-T}$.

There are only $h+1$ possible integers in $[0,h]$. Summing the bound there gives $O_a((h+1)\Delta Lh^{-T})=O_a(h^{-a})$. For $j$ outside this interval, $p_h(j)=0$ and $|x_j|\gg\sqrt{h/L}$. The bound $|\phi P_{a,h}|\ll_a e^{-x^2/4}$ shows that the remaining grid sum is exponentially small in $h/L$, by comparison with an integral on each tail. This proves both estimates.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{shape}]
On the enlarged interval $|x|\le C\sqrt L+2$, \eqref{coefbound} and $c_1=c_2=0$ imply that $P_{a,h}=1+o(1)$ and its first two derivatives are $o(1)$ for fixed $a,C$. Take $a>C^2/2+3$. There $\phi(x)\ge h^{-C^2/2-o(1)}$, so the relative error in Theorem~\ref{all} is $o(\Delta^2)$. Positivity follows. Uniformly at the three grid points in question,
\[
 \log p_h(j)=\log\Delta+\log\phi(x_j)+\log P_{a,h}(x_j)+o(\Delta^2).
\]
The centered second difference of $\log\phi$ is $-\Delta^2$ and that of $\log P_{a,h}$ is $o(\Delta^2)$ by the second derivative bound. Taking the negative of the second difference proves the claim.
\end{proof}

\section{Resolving adjacent masses}\label{mode}
We now prove the modal statement independently of the arbitrary-order truncation. We first keep the skewness exact. Put
\[
 b_h=\frac{\gamma}{2\Delta}=
 \frac{\E(S-\mu)^3}{2\sigma^2}.
\]
\begin{lem}[Neighbor comparison]\label{neighbor}
Uniformly for bounded $j-\mu$,
\begin{equation}\label{neigh}
 \frac{p_h(j+1)-p_h(j)}{\phi(0)\Delta^3}
 =\mu-j-\tfrac12-b_h+O_\varepsilon(h^{-1/2+\varepsilon}).
\end{equation}
Moreover all maximizers lie in $|x_j|<1/2$ for large $h$, and throughout $|x_j|\le 1/2$ the second differences of the masses are strictly negative.
\end{lem}
\begin{proof}
Write $\nabla v(j)=v(j+1)-v(j)$ and $d_j=p_h(j)-\Delta g_4(x_j)$. Use \eqref{small} and \eqref{smoothbound} with $r=2$, and choose $K$ so that $cK^2>4$. For $s=0,1,2$ Fourier inversion gives
\[
 2\pi|\nabla^s d_j|
 \le \Delta\!\int_{|t|\le KL}|e^{-it\Delta}-1|^s|\chi(t)-E_4(t)|\,dt
       +O((L/h)^2).
\]
Indeed the other two integrals have multiplier of modulus at most $2^s$. The exceptional term contributes $O(\Delta\sigma(L/h)^2)$, and both Gaussian tails fit the same bound. The central multiplier is bounded by $|t\Delta|^s$ for $s>0$. Hence
\begin{equation}\label{diff}
 \sup_j|d_j|\le h^{-3/2+o(1)},\qquad
 \sup_j(|\nabla d_j|+|\nabla^2 d_j|)\le h^{-2+o(1)} .
\end{equation}
This is the gain from differencing before estimation. Subtracting two separate pointwise error bounds would lose it.

All fixed derivatives of $g_4$ are uniformly bounded. With $y=(j+1/2-\mu)\Delta$ a symmetric Taylor expansion gives
\[
 p_h(j+1)-p_h(j)=\Delta^2 g_4'(y)+O(\Delta^4)+O(h^{-2+o(1)}).
\]
Using $(H_k\phi)'=-H_{k+1}\phi$, $H_4(0)=3$, $H_5(0)=0$ and $y=O(\Delta)$, we get
\[
 g_4'(y)=\phi(0)\big(-y-\gamma/2\big)
       +O(\Delta^3+|\gamma|\Delta^2+|\kappa_4|\Delta).
\]
The bounds after \eqref{small} and $\Delta\asymp\sqrt{L/h}$ prove \eqref{neigh}.

Also $p_h(j)/\Delta=\phi(x_j)+o(1)$ uniformly, so comparison with the integer closest to $\mu$ excludes every $|x_j|\ge1/2$ from the set of maximizers. By \eqref{diff},
\[
 p_h(j+1)-2p_h(j)+p_h(j-1)
   =\Delta^3\big(\phi''(x_j)+o(1)\big).
\]
Here $g_4''=\phi''+o(1)$ uniformly and $h^{-2+o(1)}=o(\Delta^3)$. Since $\phi''(x)=(x^2-1)\phi(x)$ is bounded strictly below zero on $[-1/2,1/2]$, the result follows.
\end{proof}

\subsection{The arithmetic shift}
We give the reduction of the constant to two singular-series estimates, following \cite[Section 8]{gk}. Write $D_q=q/\varphi(q)$ and $\lambda=D_q/L$. For an ordered tuple of distinct shifts define its singular series as the product over primes of $(1-\nu_p/p)(1-1/p)^{-k}$ where $\nu_p$ counts its distinct classes modulo $p$ and $k$ is its length. Let $S_k$ be the sum of these series over ordered distinct shifts from $[1,h]$ and $S_{k,q}$ the corresponding sum with only primes dividing $q$. In this subsection subscripts $k=2,3$ on these sums refer to tuple length. Put
\[
 R_2=S_2-(h)_2,\qquad
 R_3=S_3-(h)_3-3(h-2)R_2,
\]
and similarly $R_{2,q},R_{3,q}$.

\head{Normalization} In \cite[p.~2, above (1.1)]{dlb}, $R_3(h)$ sums over ordered triples of distinct shifts. For $D=\{d_1,d_2,d_3\}$ write $\mathfrak S(D)$ for the product above. Inclusion--exclusion \cite[eqs.~(5), (8)--(9)]{ms} gives
\[
 \mathfrak S_0(D)=\mathfrak S(D)-
 \sum_{\substack{I\subset D\\ |I|=2}}\mathfrak S(I)+2.
\]
Each of the three coordinate pairs contributes $(h-2)S_2$. Thus the sum is $S_3-3(h-2)S_2+2(h)_3=R_3$, with no factor of $3!$. Repeated shifts enter only when expanding the third moment of the centered count below. Since $\log_2 h=B$ in \cite{dlb}, the relative error $O(B^{12}/L)$ gives the absolute error below. By \cite{ms} and \cite[p.~2, Theorem~1.1, v2]{dlb} we obtain
\begin{equation}\label{inputs}
 R_2=-hL+O(h),\qquad R_3=\tfrac94hL^2+O\big(hL(1+B^{12})\big).
\end{equation}
These are the only singular-series asymptotics used for the mode.

Every omitted prime exceeds $h$. For $k=2,3$ we have
\[
 S_{k,q}=S_k\prod_{p>h}\frac{(1-1/p)^k}{1-k/p}
 = S_k\left(1+\binom{k}{2}P+O(h^{-2})\right),
 \qquad P=\sum_{p>h}p^{-2}=O(h^{-1}).
\]
Indeed the cubic remainder sums to $O(h^{-2})$ and $P^2=O(h^{-2})$. Hence $R_{2,q}=R_2+O(h)$. In the centered triple sum the leading tail cancels:
\[
 R_{3,q}-R_3=3P\big(S_3-(h-2)S_2\big)+O(h)
 =3P\big(2(h-2)R_2+R_3\big)+O(h)=O(hL).
\]
For $Z_i=D_q\ind_{(n+i,q)=1}-1$ the mean is zero and
$Z_i^2=(D_q-2)Z_i+(D_q-1)$. By CRT the sum of the joint moments of the $Z_i$ over distinct indices equals $R_{k,q}$ for $k=2,3$. Expanding according to repeated indices gives
\begin{align*}
 D_q^2\sigma^2&=R_{2,q}+h(D_q-1)=(\lambda-1)hL+O(h),\\
 D_q^3\E(S-\mu)^3
 &=R_{3,q}+3(D_q-2)R_{2,q}+h(D_q-2)(D_q-1)\\
 &=(\lambda-3/2)^2hL^2+O\big(hL(1+B^{12})\big).
\end{align*}
By Mertens' product theorem $D_q=uL+O(1)$. Dividing yields
\begin{equation}\label{shift}
 b_h=\frac{(\lambda-3/2)^2}{2\lambda(\lambda-1)}+O(R_h)
     = b+O(R_h).
\end{equation}
The quantities $\gamma_E$ and $\gamma$ play different roles. The former is constant, while the latter is the standardized third cumulant.

\begin{proof}[Proof of Theorem~\ref{modethm}, location]
In \eqref{neigh} take $j=m-1$ and $j=m+1$. The respective main terms are $f+1/2-b_h$ and $f-3/2-b_h$. Since $0<b<1/2$, the first is uniformly positive and the second uniformly negative for large $h$. The first differences decrease throughout the central interval by Lemma~\ref{neighbor}, and all maximizers are there. Hence only $m,m+1$ can maximize the mass. Taking $j=m$ now proves \eqref{contrast} by \eqref{shift}, with the stated conclusions on each side of the transition. In particular at integer $\mu$ the unique mode is $\mu$.
\end{proof}

\section{Counting the lengths}\label{lengths}
The fractional parts of the means are deterministic. Their distribution follows from an identity that treats primes and composites differently.
\begin{lem}\label{lengthlaw}
For every interval $I\subseteq[0,1)$, with any endpoint convention, uniformly in $I$,
\[
 \#\{3\le h\le X:\{\mu_h\}\in I\}=|I|X+O(X/\log X),\qquad
 \mu_h=h\prod_{p\le h}(1-1/p).
\]
\end{lem}
\begin{proof}
Put $\rho_h=\mu_h/h$. Direct multiplication gives
\[
 \mu_{h+1}-\mu_h=
 \begin{cases}
 0,&h+1\text{ prime},\\
 \rho_h,&h+1\text{ composite}.
 \end{cases}
\]
On a block $Y_0\le h<2Y_0$ the nonzero steps all equal
$d_{Y_0}(1+O(1/\log Y_0))$, where $d_{Y_0}=e^{-\gamma_E}/\log Y_0$, by Mertens' theorem. On any consecutive part of this block, delete the zero steps together with their left endpoints. This removes $O(Y_0/\log Y_0)$ observations by the prime number theorem. The remaining left endpoints form a mesh with step lengths in $[d_{Y_0}(1-\epsilon),d_{Y_0}(1+\epsilon)]$ for $\epsilon=O(1/\log Y_0)$, including the last step up to the final right endpoint.

For any complete unit interval in the range of this mesh, the number of left endpoints in its translate of $I$ is
$|I|/d_{Y_0}+O(1+\epsilon/d_{Y_0})$ by the two step bounds. The number in the entire unit interval is $1/d_{Y_0}+O(1+\epsilon/d_{Y_0})$. Therefore the discrepancy per unit interval is $O(1)$, regardless of endpoints. There are $O(1+Y_0 d_{Y_0})$ such intervals, and the two partial intervals cost $O(1/d_{Y_0})$. Restoring the deleted observations gives discrepancy $O(Y_0/\log Y_0)$ on the block. Summing dyadically proves the lemma, since blocks below $\sqrt X$ cost $O(\sqrt X)$ in total.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{modethm}, density]
For $\sqrt X\le h\le X$ the error $R_h$ is $O(R_X)$. Outside a fixed multiple of $R_X$ around $\tau$, the event $n_h\notin\calM_h$ coincides with $\{\mu_h\}\in[1/2,\tau)$. The interval has length $b$. By Lemma~\ref{lengthlaw} the exceptional interval contains $O(XR_X+X/\log X)$ lengths, and the omitted initial segment costs $O(\sqrt X)$. This proves \eqref{density}. Ties lie in the same exceptional interval.
\end{proof}

\section{Scope and reproducibility}
The localization uses the third-moment input only through \eqref{shift}. If that input is set aside, the local expansion, the central shape and the signed comparison \eqref{neigh} with $b_h$ still hold. In particular a generic local central limit theorem alone cannot resolve the sign in \eqref{contrast}. The estimate near the mode concerns a fixed number of lattice spacings. Global log-concavity and a tie classification for every $h$ remain outside the conclusions.

This working version reorganizes \cite{old} around local approximation. The separate results on marked observables and the Stein estimate remain in that version. A small length illustrates the importance of the asymptotic qualification. At $h=46$ the mean is $6.519092\ldots$ and the two masses are
\[
 p_{46}(6)=\frac{1343219110774}{5051259201417},\qquad
 p_{46}(7)=\frac{568410977832}{2086564805689}.
\]
The unique mode is $7$, and $b_{46}=-0.029534395\ldots$ has the opposite sign from its limit $b$. Using the limiting threshold $\tau$ without an error term at this length would select $6$. The exact computation starts with all positions, counts the surviving subsets after each possible residue deletion through $\lceil h/2\rceil$, and then uses the one-prime generating polynomial update from Section~\ref{smooth}.

The supplied Python program checks finite distributions, the Hermite coefficients, the frequency multiplier for differences, the arithmetic normalization, the sum over ordered distinct triples and the two separate diagonal contributions, and the mesh identity. These finite tests illustrate the formulas and do not establish an asymptotic threshold. OpenAI ChatGPT assisted with the mathematical development, exposition and code.

\end{document}